\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=25mm,top=24mm,bottom=24mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{xcolor,fancyhdr,hyperref}
\pdftrailerid{}
\definecolor{navy}{HTML}{16385A}
\definecolor{teal}{HTML}{006D64}
\definecolor{slate}{HTML}{465F76}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={Arakelov size and the van der Geer-Schoof maximum conjecture},pdfauthor={Chung Pang Mok, Huimin Zheng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\OO}{\mathcal O}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\RR}{\mathbf R}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\CC}{\mathbf C}
\newcommand{\NN}{\mathrm N}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ii}{\mathrm i}
\newcommand{\E}{\mathbf E}
\newcommand{\dd}{\mathrm d}
\newcommand{\vp}{\mathfrak p}

\newcommand{\subh}[1]{\par\smallskip\noindent{\bfseries\color{teal}#1}\quad}
\newtheorem{corollary}{Corollary}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\ud}{\mathrm d}
\newcommand{\Th}{\mathcal S}
\newcommand{\eps}{\varepsilon}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-2.6ex plus -.5ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{navy}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.4ex minus -.2ex}{.6ex plus .1ex}{\normalfont\normalsize\bfseries\color{teal}}}
\makeatother
\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\LARGE\bfseries\color{navy} Arakelov size and the van der Geer--Schoof\\[3pt]
maximum conjecture\par}
\medskip
{\large\color{teal}A sextic counterexample and two cases of uniqueness\par}
\medskip
{\large Chung Pang Mok and Huimin Zheng\par}
\end{center}
\begin{abstract}
The splitting field of $X^3-X^2-X-1$ disproves the maximum conjecture of van der Geer and Schoof. It satisfies both Galois hypotheses. Its unique maximizing class has order three, its inverse is the unique minimum, and the trivial class is a strict local maximum. A finite Gaussian sum proves the strict inequality. Fourier interpolation locates the extrema. We also prove that the trivial class uniquely maximizes Arakelov size in every totally real Galois field and every CM field with transitive automorphisms on the infinite places. It follows that six is the least possible degree of a counterexample.
\end{abstract}

\section{The conjecture and the results}\label{intro}
Let $F$ be a number field of degree $d$. A degree-zero Arakelov class is represented by a fractional ideal $I\ne0$ and weights $s_\sigma>0$, equal on conjugate embeddings, with
\[
 \NN(I)\prod_\sigma s_\sigma=1,\qquad
 (I,s)\sim(b^{-1}I,(s_\sigma|\sigma b|)_\sigma),\quad b\in F^\times .
\]
Here $\NN$ is the absolute ideal norm. Summing over all $d$ embeddings, put
\[
 Q_s(v)=\sum_\sigma s_\sigma^2|\sigma v|^2,\qquad
 h^0(I,s)=\log\sum_{v\in I}e^{-\pi Q_s(v)}.
\]
At a real place of coefficient $x$ the weight is $s_\sigma=e^{-x}$. A complex place of divisor coefficient $x$ contributes $2e^{-x}|\sigma v|^2$ by \cite[\S\S2--3]{vgs}. Write $0=[\OO_F,\mathbf1]$. Van der Geer and Schoof \cite[p.~15]{vgs} predicted $h^0(C)\le h^0(0)$ for all $C\in\Pic^0(F)$ if $F$ is Galois over $\QQ$ or over an imaginary quadratic field. Their inequality allows ties.

Let $F\subset\CC$ be the splitting field of $f(X)=X^3-X^2-X-1$. Write $\alpha_1=\alpha>1$ for the real root and $\alpha_2,\alpha_3$ for the others. Label the three complex places by embeddings $\sigma_i$ with $\sigma_i(\alpha_i)=\alpha$. Set $a=\log\alpha$ and take $D$ with zero finite part and
\[
 (x_1,x_2,x_3)=\tfrac a3(2,-1,-1),\qquad
 (s_1^2,s_2^2,s_3^2)=(\alpha^{-2/3},\alpha^{1/3},\alpha^{1/3}).
\]

\begin{theorem}\label{thm}
The class $D$ has order three and $h^0(D)-h^0(0)>2\cdot10^{-12}$. On $\Pic^0(F)$ the unique maximum is at $D$ and the unique minimum at $-D$. The point $0$ is a strict local maximum.
\end{theorem}
\begin{theorem}\label{pos}
If $F$ is totally real or CM and $\operatorname{Aut}(F)$ is transitive on its archimedean places, then $h^0$ on $\Pic^0(F)$ has its unique maximum at $0$.
\end{theorem}

Sections~\ref{units}--\ref{finite} prove the counterexample. Sections~\ref{integral}--\ref{fourier} give a second comparison and prove uniqueness. Sections~\ref{trans}--\ref{cm} prove Theorem~\ref{pos} and minimality of the degree. Section~\ref{cyc} gives a quantitative application to cyclotomic units.

\subh{Earlier formulations.}
The 1998 versions \cite[p.~14]{early} omitted the field hypotheses. Francini \cite[p.~227]{frcubic} records failures for the cubic field of discriminant $-23$ and for $\QQ(\sqrt[3]{10})$. Both have mixed signature and neither contains a quadratic field. Tran \cite[\S1]{tran} gives further examples in degree four outside the hypotheses. Theorem~\ref{thm} addresses the restricted formulation of 1999 \cite[p.~15]{vgs}.

\newpage
\section{Units and small norms in the sextic field}\label{units}

The polynomial $f$ has no rational root and has discriminant $-44$. Thus $\Gal(F/\QQ)=S_3$ and $F$ is cyclic of degree three over $K=\QQ(\sqrt{-11})$. It is totally imaginary and non-CM, since every cubic subfield has signature $(1,1)$. This lies outside the results for quadratic extensions of imaginary quadratic fields \cite{tran} and for imaginary cyclic sextic fields \cite{ttf}. Since $|\alpha_2|=|\alpha_3|=\alpha^{-1/2}$, we have $\deg D=0$ and $3D=\operatorname{div}(\alpha^{-1})$.

Count one representative of each nonzero pair $\{v,-v\}$ in $\OO_F$. We use
\[
 Q_s(v)=2\sum_{i=1}^3s_i^2|\sigma_i v|^2,\qquad
 S(s)=\sum_{\{\pm v\}}e^{-\pi(Q_s(v)-6)},\qquad e^{h^0}=1+2e^{-6\pi} S(s).
\]
We also write $S(C)$ for the sum at a class $C$ with this ideal representative.

Write $E=\QQ(\alpha)$, $A_2=\{n\in\ZZ^3:\sum_i n_i=0\}$ and
$\lambda(v)=(\log|\sigma_i(v)|^2)_i$. The hexagonal shape is known for this type of field \cite[Proposition 4.8]{shape}. We need the scale and the position of the lattice relative to the coordinates.

\begin{lemma}\label{unitlattice}
The map $\lambda$ identifies $\OO_F^\times/\{\pm1\}$ with $aA_2$.
\end{lemma}

\begin{proof}
First $\Delta_E=-44$. Indeed, $f(X+1)=X^3+2X^2-2$ is Eisenstein at $2$, so $2$ ramifies. The only possible nontrivial index $[\OO_E:\ZZ[\alpha]]=2$ would give odd discriminant $-11$.

The units of $E$ positive in its real embedding form $\alpha^{\ZZ}$. Otherwise, dividing by a power of $\alpha$ and, if needed, replacing the result $v$ by $\alpha/v$, we obtain a unit $1<v\le\sqrt{\alpha}<\sqrt2$. It generates $E$, and its other conjugates have modulus $v^{-1/2}$. Divide each row of its Vandermonde matrix by the corresponding conjugate. The absolute determinant is unchanged and the columns now have exponents $-1,0,1$. Hadamard's inequality gives
\[
 44\le|\disc(v)|\le3(v^{-2}+2v)(v^2+2/v)
 \le3(1/2+2\sqrt2)(2+\sqrt2)<44 ,
\]
since both factors increase for $v\ge1$.

Let $c$ be ordinary complex conjugation on $F\subset\CC$. Its fixed field is $E$. For any unit $u$, normality gives $\sigma_i(u)\in F$, so $\sigma_i(u)c(\sigma_i(u))$ is a positive unit in $E$. Thus $\lambda(u)\in aA_2$ by the norm identity. This applies $c$ \emph{after} $\sigma_i$ and does not require a central conjugation.

Put $v_i=\alpha_i(\alpha_i-1)$. The identities
\[
 (\alpha_i-1)^3=2/\alpha_i^2,\qquad v_i^3=2\alpha_i
\]
show that $v_i/v_j$ is a unit, since its cube is a unit and $\OO_F$ is integrally closed. We have
\[
 \lambda(v_i/v_j)=a(e_i-e_j),\qquad
 \lambda(v_1)=\tfrac{\log4}{3}(1,1,1)+\tfrac a3(2,-1,-1).
\]
The differences generate $aA_2$. The kernel on units consists of roots of unity by Kronecker's theorem. Every abelian subfield is contained in $K$, so these are just $\pm1$.
\end{proof}

In particular $\log s^2$ at $D$ does not belong to $aA_2$. As $3D=0$ in the class group, the order is exactly three.

\subh{Nonunits.}
Let $m=|\NN_{F/\QQ}(v)|$ for $0\ne v\in\OO_F$. If $\prod s_i^2=1$, the arithmetic--geometric mean inequality gives $Q_s(v)\ge6m^{1/3}$. Hence $Q_s(v)<12$ implies $m<8$. The polynomial $X^2-X+3$ of $(1+\sqrt{-11})/2$ has no root modulo $2$ or $7$, and $f$ has no root modulo $3$ or $5$. This rules out prime ideals of those four norms and also ideals of norm $6$. An ideal of norm $4$ must be prime. Since $\vp=(v_1)$ has norm $4$ and $\vp^3=(2)$, it is the only such ideal. All elements below the cutoff therefore have the form $u$ or $v_1u$ with $u$ a unit.

\newpage
\section{Finite comparison}\label{finite}

Let $C_0=0$, $C_1=D$, $C_2=-D$ and $t=\alpha^{1/3}$. At $C_k$, the pairs of norm $m=1$ or $4$ correspond bijectively to the ordered triples
\[
 Q=2m^{1/3}\sum_i t^{j_i},\qquad
 \sum_i j_i=0,\qquad j_i\equiv k-\mathbf 1_{m=4}\pmod3 .
\]
Indeed, the unit contributes $3n$ with $n\in A_2$, multiplication by $v_1$ adds $(2,-1,-1)$, and the metrics at $D,-D$ add $(-2,1,1)$ and its negative, respectively. These are translates of $3A_2$. Since $t^9>6$, the condition $Q<12$ forces every $j_i\le8$, hence also $j_i\ge-16$.

The table lists all sorted triples below the cutoff. Count each distinct permutation once. The last column encloses $10^{10}$ times the contribution of the entire row to $S$.

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{cc l r r}
\toprule
Class & $m$ & Sorted triples & Pairs & Scaled contribution\\
\midrule
$0$ & 1 & $(-9,3,6),(-6,0,6),(-6,3,3)$ &25&$[15479258513,15479258514]$\\
&& $(-3,-3,6),(-3,0,3),(0,0,0)$\\
&4&$(-4,2,2),(-1,-1,2)$&6&$[128500,128501]$\\
\midrule
$D$&1&$(-8,1,7),(-8,4,4),(-5,-2,7)$&27&$[15480987435,15480987436]$\\
&& $(-5,1,4),(-2,-2,4),(-2,1,1)$\\
&4&$(-3,0,3),(0,0,0)$&7&$[175822,175823]$\\
\midrule
$-D$&1&$(-10,5,5),(-7,2,5),(-4,-4,8)$&24&$[14886036318,14886036319]$\\
&& $(-4,-1,5),(-4,2,2),(-1,-1,2)$\\
&4&$(-2,-2,4),(-2,1,1)$&6&$[147050,147051]$\\
\bottomrule
\end{tabular}
\end{center}

The rational checks in \texttt{verify.py} use lower bounds for $t,4^{1/3},\pi$ of
\[
 1.225226781329576,\quad 1.587401051968199,\quad 3.141592653589793 .
\]
Adding $10^{-15}$ gives upper bounds. Check the first two by substitution and the third by the alternating series in Machin's formula. For $0\le z\le19$, let $P=\sum_{j=0}^{80}z^j/j!$. Then $P\le e^z\le P+2z^{81}/81!$ by bounding the ratios of successive omitted terms. Invert these bounds to enclose the summands.

\subh{Tail bound.}
The lattice has real dimension six and minimum distance at least $\sqrt6$. Packing balls of radius $\sqrt6/2$ bounds the number of nonzero pairs with $Q\le b$ by $V(b)=(1+2\sqrt{b/6})^6/2$. For $b\ge B\ge12$, $(\log V)'(b)\le3/b\le3/B$. Writing each summand as an integral starting at its own squared length gives, for $\rho>3/B$,
\[
 \sum_{Q\ge B}e^{-\rho(Q-6)}
 \le\int_B^\infty \rho e^{-\rho(b-6)}V(b)\,\dd b
 \le \frac{\rho}{\rho-3/B}V(B)e^{-\rho(B-6)} .\tag{1}\label{pack6}
\]
At $B=12,\ \rho=\pi$ the bound is below $0.000012$. Thus
\[
 S(D)>1.548116,\quad S(0)<1.547951,\quad S(D)-S(0)>0.000165.
\]
With $L=2e^{-6\pi}$, monotonicity and $\log(b/c)\ge(b-c)/b$ for $b\ge c>0$ give
\[
 h^0(D)-h^0(0)>\frac{0.000165L}{1+1.548116L}>2\cdot10^{-12}.
\]
In fact the three unit orbits $(-2,1,1),(-2,-2,4),(-5,1,4)$ at $D$ alone contribute at least $(14419821095+756033996+304384003)10^{-10}>1.5480239$. These twelve pairs already beat the entire sum at $0$. No class number or uniqueness argument is needed for the counterexample.

\newpage
\section{An integral basis and an independent comparison}\label{integral}

Write $A=\alpha_1$, $B=\alpha_2$, $C=\alpha_3$. Since $B+C=1-A$ and $BC=A^{-1}\in\ZZ[A]$, the products of $1,A,A^2$ with $1,B$ give a basis of $\ZZ[A,B]$. Its discriminant is
\[
       \disc(f)^2\,\NN_{E/\QQ}((B-C)^2)=(-44)^3 .
\]
Indeed, each embedding of $E$ gives a pair of extensions, and the product of the three squared root differences is $\disc(f)$. Replace $A^2B$ by
\[
             w=(A-1)^2(B-1)/2.
\]
This is integral since $w^3=A^{-4}B^{-2}$. The change of basis has determinant $1/2$, giving discriminant $-44^3/4=-21296$. On the other hand $\Delta_F$ is divisible by $\Delta_E^2$ and $\Delta_K^3$ by the tower formula, hence by $2^4\cdot11^3=21296$. Consequently
\[
        \Delta_F=-21296,\qquad 1,A,A^2,B,AB,w
        \quad\text{is an integral basis.}
\]
The Minkowski ideal class bound is
\[
             (4/\pi)^3\,\frac{6!}{6^6}\sqrt{21296}<5 .
\]
The only integral ideals of norm below five are $\OO_F$ and $\vp$, both principal. Thus the class number is one. If the finite ideal is $b\OO_F$, writing its elements as $bv$ gives the equivalent representative with ideal $\OO_F$ and weights $s_i|\sigma_i b|$.

\subh{Direct enumeration.}
The second certificate, \texttt{direct.py}, uses the displayed integral basis without the unit parametrization. The images of $(A,B)$ are taken to be $(A,B),(B,C),(C,A)$, in the order of places $1,3,2$. The last two weights agree. Set $b=(1-\alpha)/2$ and $h=1/\alpha-b^2$. The other roots are $b\pm\ii\sqrt h$. A pair $(p,q)$ represents $p+\ii q\sqrt h$, so the real inner product with $(r,s)$ is $pr+hqs$. This gives rational interval enclosures for the Gram matrix $G$ after multiplying by $2s_i^2$ and summing over the places.

Let $U$ be the matrix of interval midpoints and $\varepsilon$ the largest half-width. As quadratic forms, with $G_-=U-6\varepsilon\,\mathrm{Id}$,
\[
      G_-\le G\le G_-+12\varepsilon\,\mathrm{Id}
\]
by $\|n\|_1^2\le6\|n\|_2^2$. The program bisects the interval $1<t<2$ on the grid $10^{-46}\ZZ$ and rounds the interval arithmetic for $G$ outwards on that grid. It verifies a rational $LDL^{\mathsf T}$ decomposition of $G_-$ with positive pivots. Starting at the last coordinate, it solves the successive integer quadratic inequalities for $G_-[n]\le T=257/8$, taking the last nonzero coordinate positive. Each selected vector stays below the cutoff after adding the error bound $12\varepsilon\|n\|_2^2$. All omitted vectors have $Q>T$. Formula~\eqref{pack6} bounds their normalized mass by $10^{-30}$.

The counts at $0,D,-D$ are $567,618,592$ pairs. For $e^{-z}$ the program divides $z$ by $128$, uses the alternating sums through degrees $35$ and $36$, then squares seven times with outward rounding. The logarithm is bounded by its sixth and fifth degree expansions at one. The result is
\[
 2.313534914774956759\ \le\ 10^{12}\big(h^0(D)-h^0(0)\big)
 \ \le\ 2.313534914774956760 .
\]

\newpage
\section{Interpolation at the three fixed points}\label{interp}

Put $H=\{X\in\RR^3:\sum X_i=0\}$ and $X_i=\log(s_i^2)/a$. The class number and Lemma~\ref{unitlattice} identify $\Pic^0(F)$ with $H/A_2$. In these coordinates $S$ is the function
\[
 G(X)=\sum_{v\in(\OO_F\setminus\{0\})/\{\pm1\}}
       \exp\left(6\pi-2\pi\sum_i e^{aX_i}|\sigma_i(v)|^2\right).
\]
Automorphisms permute $\OO_F$ and realize all permutations of the three places, as is seen by labeling each place by the root it sends to $\alpha$. Hence $G$ is symmetric. Put
\[
 z_j=e^{2\pi\ii X_j},\qquad z_1z_2z_3=1,\qquad
 \omega=e^{2\pi\ii/3},\qquad u=(z_1+z_2+z_3)/3.
\]
The map $X\mapsto(z_j)_j$ identifies $H/A_2$ with this product-one torus. Indeed one can adjust the sum of three arguments by a multiple of $2\pi$, and the kernel on $H$ is $A_2$. The first two phases give free circle coordinates, so characters are indexed by integer triples modulo the diagonal. At $C_\ell$ all $z_j=\omega^\ell$. For any distinct $i,j$, define
\[
 b_\ell=\frac{1+2\Re(\omega^{-\ell}u)}{3}
 =\frac{|1+\omega^{-\ell}z_i+\omega^\ell\overline z_j|^2}{9},
 \qquad \ell=0,1,2 .
\]
The equality follows on expanding the square and using $z_1z_2z_3=1$. Thus the $b_\ell$ are nonnegative, sum to one, and satisfy $\sum_\ell b_\ell\omega^\ell=u$. Fixing $j$ and subtracting the two expressions inside the absolute value for the two remaining indices gives $|z_i-z_k|\le6\sqrt{b_\ell}$ for any $i,k$. Consequently
\[
 3(b_0b_1+b_1b_2+b_2b_0)
   =1-|u|^2=\frac19\sum_{i<j}|z_i-z_j|^2\le12b_\ell . \tag{2}\label{bary}
\]

\begin{lemma}\label{characters}
Let $n\in\ZZ^3/\ZZ(1,1,1)$, write $M=\max n_i-\min n_i$, and let $P_n$ be the average of $\chi_n(X)=e^{2\pi\ii n\cdot X}$ over coordinate permutations. Then
\[
 \left|P_n(X)-\sum_{\ell=0}^2 b_\ell\chi_n(C_\ell)\right|
 \le M(M-1)(1-|u|^2).
\]
\end{lemma}

\begin{proof}
Subtracting the median coordinate of $n$ gives a monomial $z_i^p\overline z_j^{\,q}$ with $p,q\ge0$ and $p+q=M$. Both terms in the difference are expectations of a product of $M$ unit complex numbers $W_r$. In the first model apply a single uniform random permutation to the indices of the monomial. In the second choose a single index $\ell$ with probability $b_\ell$ and evaluate the monomial at $C_\ell$. Each factor has the same mean $m_r$ in both models, either $u$ or $\bar u$, and variance $1-|u|^2$.

In either model telescoping gives
\[
 \E\prod_r W_r-\prod_r m_r
  =\sum_r\left(\prod_{s>r}m_s\right)
    \E\left[(W_r-m_r)\left(\prod_{s<r}W_s-\prod_{s<r}m_s\right)\right],
\]
where we used $\E(W_r-m_r)=0$. The last difference has modulus at most $\sum_{s<r}|W_s-m_s|$. Cauchy--Schwarz bounds each resulting expectation by $1-|u|^2$ without an independence assumption. The error is at most $\binom M2(1-|u|^2)$ in each model. Adding the two bounds proves the lemma.
\end{proof}

In particular, the constant term and the permutation averages with $M=1$ interpolate exactly. The remaining terms must be controlled uniformly even near the fixed points.

\newpage
\section{Fourier bound and global extrema}\label{fourier}

The series defining $G$ converges normally on $\sum X_i=0$, $|a\Im X_i|<\pi/2$, by comparison on compact sets with a real Gaussian sum. Its continuation is holomorphic and periodic. For $M\ge1$ choose $n_j=\max n_i$, $n_k=\min n_i$ and set $Y=-(e_j-e_k)/a$. With probability Haar measure on $H/A_2$,
\[
 \widehat G(n)=\int G(X)e^{-2\pi\ii n\cdot X}\,\dd X
      =e^{-2\pi M/a}\int G(X+\ii Y)e^{-2\pi\ii n\cdot X}\,\dd X.
\]
Indeed, translate the entire integrand by $\ii tY$, $0\le t\le1$. Its derivative in $t$ integrates to zero by holomorphy and periodicity. The sign follows from $n\cdot Y=-M/a$.

Put $\gamma=(\cos 1)^{2/3}>0.65$. The squared weights $e^{aX_i}\cos(aY_i)/\gamma$ have product one. Write $Q'$ for their squared length. Since $Q'\ge6$ on nonzero elements and $\pi\gamma>2$,
\[
 |G(X+\ii Y)|\le e^{6\pi(1-\gamma)}\sum_{\{\pm v\}} e^{-2(Q'(v)-6)}
  \le e^{2.1\pi}\left(63+\frac{2V(12)}{2-1/4}e^{-12}\right)<50000.
\]
Here the sum is over nonzero pairs. Below $12$ these give distinct nonzero residues modulo $2\OO_F$. A nonzero vector of $2\OO_F$ has $Q^\prime\ge24$. A collision between different pairs would give two nonzero vectors $v\pm w$ in $2\OO_F$ and hence $Q'(v)+Q'(w)\ge24$ by the parallelogram identity. The rest follows from~\eqref{pack6}. Since $a<0.61$, we have
\[
 |\widehat G(n)|\le50000e^{-2\pi M/a}<50000\,r^M,\qquad r=1/20000.
\]
Representing frequencies by triples with minimum zero gives $(M+1)^3-2M^3+(M-1)^3=6M$ of range $M\ge1$. The Fourier series converges absolutely and recovers $G$ by uniqueness of Fourier coefficients. Average the identity $G=\sum_n\widehat G(n)\chi_n$ over permutations. The left side is unchanged. Using Lemma~\ref{characters} and~\eqref{bary} on the right gives
\[
 \left|G(X)-\sum_{\ell=0}^2 b_\ell S(C_\ell)\right|
 \le 12\cdot50000\cdot6\left(\sum_{M\ge2}M^2(M-1)r^M\right)\min_\ell b_\ell
 \le0.037\min_\ell b_\ell . \tag{3}\label{error}
\]
The series starts at $4r^2$ and successive ratios are at most $5r$. The factor $\min b_\ell$ lets us compare two very close peaks using the much larger gap to the third value.

\subh{Extrema.}
Write $S_j=S(C_j)$. Section~\ref{finite} gives $0.000165<S_1-S_0<0.002$, $S_0-S_2>0.057$ and $S_1-S_2>0.058$. In~\eqref{error} use $b_2$ and $b_0$, respectively, to obtain
\[
 S_1-G(X)\ge0.000165b_0+0.021b_2,\qquad
 G(X)-S_2\ge0.020b_0+0.058b_1.
\]
If $b_\ell=1$, then $u=\omega^\ell$ forces all $z_j=\omega^\ell$, which determines $C_\ell$ modulo $A_2$. This proves uniqueness at both extremes.

In the neighborhood $b_0\ge1/2$ of $0$, \eqref{bary} implies $b_1\le8b_2$. Thus
$G(X)-S_0\le0.002b_1-0.020b_2\le-0.004b_2$. Here $b_2=0$ forces $b_0=1$. This gives the strict local maximum at $0$ and completes the proof of Theorem~\ref{thm}.\hfill$\square$

\newpage
\section{Transitivity and the least possible degree}\label{trans}

We return to arbitrary $F$ of degree $d$. The two Galois alternatives in \cite[p.~15]{vgs}, taken together, are equivalent to transitivity of $\operatorname{Aut}(F)$ on the infinite places. Indeed, Galois extensions of $\QQ$ have this property. Over an imaginary quadratic base one can represent every place by the unique embedding in its conjugate pair extending a fixed embedding of the base. The relative Galois group acts transitively on these embeddings.

Conversely, transitivity rules out mixed signature. If $F$ is totally real, each place has trivial stabilizer, so there are $d$ automorphisms. In the totally imaginary case, a stabilizer injects into the permutations of the two embeddings at that place, since fixing an embedding forces the identity. The group thus has order $d$ or $d/2$. In the latter case its fixed field is quadratic and $F$ is Galois over it. A real quadratic fixed field would give two different restrictions of the infinite places, both fixed by the action, contradicting transitivity. The fixed field is therefore imaginary quadratic. For a CM field complex conjugation fixes every place, so transitivity already implies Galois over $\QQ$.

\begin{corollary}\label{minimal}
The least degree in which the conjectured inequality can fail is six.
\end{corollary}
\begin{proof}
Subject to Theorem~\ref{pos}, only totally imaginary fields of degree two or four remain below six. Imaginary quadratic fields are CM. A totally imaginary quartic Galois extension of $\QQ$ is abelian, so complex conjugation is central and its fixed field is totally real. This is again the CM case. A quartic extension of $\QQ$ containing an imaginary quadratic field is covered by Tran \cite{tran}, including the nonnormal case. Theorem~\ref{thm} supplies the example of degree six.
\end{proof}

The distinction in Theorem~\ref{pos} is the existence of one automorphism $c$ satisfying $\sigma(cx)=\overline{\sigma x}$ at every embedding. For totally real fields take the identity. For CM fields take the involution over the maximal totally real subfield. Conversely a nonidentity such $c$ is an involution with totally real fixed field of index two and rules out real embeddings. It is this property that makes the products of coordinate differences in Section~\ref{lagsec} arithmetic norms. In Section~\ref{units} complex conjugation was instead applied to the image in a fixed copy of $F$.

\subh{Earlier results.}
For $d=1$ the class group in question is trivial. Francini \cite{fr} treats quadratic fields, and Tran and Tian \cite[Theorem~1.1]{tt} treat cyclic cubic fields. These settle Theorem~\ref{pos} for $d<4$. Theorem~\ref{pos} also recovers the CM cases of \cite{tran,ttf}. Examples without the stated field hypotheses are discussed in \cite[\S1]{tran}. We develop the higher-degree bounds of the earlier working note \cite{prior} below.

\subh{A common lower bound.}
For $0\ne x\in I$, put $m=[I:x\OO_F]=|\NN_{F/\QQ}(x)|/\NN(I)$. In the metric of Section~\ref{intro}, the arithmetic--geometric mean inequality gives
\[
 Q_s(x)\ge d\,m^{2/d}\ge d+2\log m .
\]
If $Q_s(x)=d$ then $m=1$ and all $s_\sigma|\sigma x|=1$, so the class is trivial. Thus nonprincipal ideal classes are included in the argument.

\newpage
\section{A discriminant inequality for short vectors}\label{lagsec}

In Sections~\ref{lagsec}--\ref{realnear} assume $F$ is totally real and $d\ge4$. Write $Q=Q_s$, $D_0=0$, and
\[
 \Th(I,s)=\sum_{x\in(I\setminus\{0\})/\{\pm1\}} e^{-\pi(Q(x)-d)},\qquad
 \exp(h^0)=1+2 e^{-\pi d}\Th .
\]
Write $q_1\le q_2\le\cdots$ for the values of $Q$ on distinct nonzero pairs, retaining equal lengths with multiplicity. Put $\delta=q_1-d$ and $\eps=3/100$. We will prove
\setcounter{equation}{3}
\begin{align}
 \delta\ge\eps&\quad\Longrightarrow\quad \Th(I,s)<0.994, \label{far}\\
 0\le\delta\le\eps&\quad\Longrightarrow\quad
 \Th(I,s)-\Th(D_0)\le-0.014\,\delta/\eps .\label{near}
\end{align}
Only \eqref{near} requires transitivity. Since $\Th(D_0)>1$, these estimates give the totally real assertion of Theorem~\ref{pos}. In Section~\ref{cm} we adapt the argument to CM fields by counting distinct coordinate tuples.

\begin{lemma}\label{lag}
For $n\ge2$, an integer $a\ge1$, and $H=n(n+a-1)$, put
\[
 C_{n,a}=\prod_{j=1}^n j^j(a+j-1)^{a+j-1}.
\]
Then $\sum_{j=1}^n q_j\ge dH C_{n,a}^{-1/H}$.
\end{lemma}

\begin{proof}
First maximize the homogeneous polynomial
\[
 P(z)=\prod_{j=1}^n z_j^a\prod_{j<k}(z_j-z_k)^2,\qquad z_j\ge0,\quad \sum_j z_j=H .
\]
A positive maximum exists at distinct positive coordinates. The Lagrange multiplier for $\log P$ is one by homogeneity. Thus
$a/z_j+2\sum_{k\ne j}(z_j-z_k)^{-1}=1$.
The monic polynomial with these roots satisfies
\[
 xP_n''+(a-x)P_n'+nP_n=0.
\]
Indeed the left side has degree at most $n-1$ and vanishes at every root. The unique monic solution is the monic Laguerre polynomial
\[
 P_n(x)=\sum_{k=0}^n(-1)^{n-k}\frac{n!}{k!}\binom{n+a-1}{n-k}x^k.
\]
For completeness, comparison of coefficients gives
\begin{align*}
 xP_n'&=nP_n+n(n+a-1)P_{n-1},\\
 P_n&=(x-2n-a+2)P_{n-1}-(n-1)(n+a-2)P_{n-2}\quad(n\ge2).
\end{align*}
Consequently $\prod_j z_j=\prod_{j=1}^n(a+j-1)$ and the absolute resultant with $P_{n-1}$ is $\prod_{j=1}^{n-1}[j(j+a-1)]^j$, by the second recursion starting at $P_0=1$. Taking the product of the first identity at the roots gives
$\prod_{j<k}(z_j-z_k)^2=\prod_{j=1}^n j^j(a+j-1)^{j-1}$. This proves $\max P=C_{n,a}$.

Choose representatives $x_1,\ldots,x_n$ for the first $n$ pairs. At embedding $i$ apply the inequality to $z_{ij}=s_i^2\sigma_i(x_j)^2$, rescaling the sum to $H$. For each $j$, $\prod_i z_{ij}\ge1$. For $j\ne k$,
\[
 \prod_i |z_{ij}-z_{ik}|=[I^2:(x_j^2-x_k^2)\OO_F]\ge1
\]
since $x_j^2\ne x_k^2$. Thus the product of the $d$ evaluations of $P$ is at least one. The upper bounds, multiplied and estimated by the arithmetic--geometric mean inequality, give
\[
 1\le C_{n,a}^d
       \left(\frac{\sum_{j=1}^n q_j}{dH}\right)^{dH}.
\]
\end{proof}

\newpage
\setlength{\parskip}{2pt}
\section{The region away from the trivial class}\label{realfar}
Assume $q_1\ge d+\eps$. Put $z_i=q_i-d$. For this section $s_n$ denotes a bound, separate from the metric weights. The table gives $1000s_n$ such that $\sum_{i\le n} z_i\ge ds_n$. Each entry follows from Lemma~\ref{lag} by the integer comparison $(n+s_n)^H C_{n,a}<H^H$.
\begin{center}\small
\begin{tabular}{c|rrrrrrr}
\toprule
$n$&2&3&4&5&6&7&8\\
$a$&4&4&5&5&6&6&6\\
$1000s_n$&236&588&1018&1494&2007&2548&3106\\
\midrule
$n$&9&10&11&12&13&14&15\\
$a$&7&7&8&8&8&9&9\\
$1000s_n$&3688&4280&4883&5499&6120&6751&7389\\
\bottomrule
\end{tabular}
\end{center}
Set $B_0=0,\ B_1=\eps,\ B_n=ds_n$ for $2\le n\le15$. The increments $b_n=B_n-B_{n-1}$ are nondecreasing. By the prefix bounds, for all $t\ge0$,
\[
 \sum_{i=1}^{15}(t-z_i)_+
 =\max_{0\le n\le15}\left(nt-\sum_{i=1}^n z_i\right)
 \le\sum_{i=1}^{15}(t-b_i)_+.
\]
Integrate against $\pi^2 e^{-\pi t}\ud t$ to bound the first fifteen contributions by $A_d=\sum_{i=1}^{15} e^{-\pi b_i}$.

Below $2d$ distinct pairs give distinct nonzero residues modulo $2I$. Indeed if $x,y$ are congruent, both $x+y$ and $x-y$ belong to $2I$. If neither vanishes, the parallelogram identity gives $Q(x)+Q(y)\ge4d$. Also $z_i\ge ds_{15}/15>0.492d$ for $i>15$. The remaining contribution below $2d$ is zero in degree four, and at most $2^de^{-0.492\pi d}$ in higher degrees.

For $m\ge d$ the number of nonzero pairs with $Q\le m$ is at most
\[
 V_d(m)=\tfrac12(1+2\sqrt{m/d})^d
\]
by packing balls of radius $\sqrt d/2$. For $m\ge2d$, $(\log V_d)'(m)\le1/4$. Write each exponential as an integral from its length squared to infinity. This bounds the contribution with $Q\ge2d$ by
\[
 \int_{2d}^\infty \pi e^{-\pi(m-d)}V_d(m)\ud m
 \le \frac{\pi}{\pi-1/4} V_d(2d)e^{-\pi d}.
\]
Any overlap with the first fifteen pairs is harmless. The following upper bounds are rounded outwards.
\begin{center}
\begin{tabular}{crrrr}
\toprule
$d$&$A_d$&Middle&Outer&Sum bound\\
\midrule
4 &0.99260&0&0.00041&0.994\\
$\ge5$&0.94391&0.01409&0.00007&0.960\\
\bottomrule
\end{tabular}
\end{center}
For the second row the three bounds are nonincreasing starting at five. This proves \eqref{far}.

\section{A uniform estimate near the trivial class}\label{realnear}
Assume $0\le\delta\le\eps$. Assume also that the automorphisms act transitively. Let $x_0$ realize $q_1$. Since
\[
 1\le[I:x_0\OO_F]\le(1+\delta/d)^{d/2}\le e^{\eps/2}<2 ,
\]
we may replace $I$ by $\OO_F$ and $x_0$ by $1$. Write the new squared weights as $e^{l_i}$, so that $\sum l_i=0$ and $\sum(e^{l_i}-1-l_i)=\delta$. With $\rho=0.257$ we have
\[
 \|l\|_2\le \rho\sqrt{\delta/\eps}.
\]
Indeed $\rho^2/2-\rho^3/6>\eps$ first forces $|l_i|<\rho$ for every $i$, and then $e^{l_i}-1-l_i\ge(1/2-\rho/6)l_i^2$ gives the asserted bound.

For $x\in\OO_F$ other than $0,\pm1$, write $m=\Tr(x^2)$ and
\[
 v_x^2=\sum_i(\sigma_i(x)^2-m/d)^2
       \le(1-1/d)(m^2-d^2).
\]
The inequality follows by averaging the $d(d-1)$ ordered products $\sigma_i(x)^2\sigma_j(x)^2$ for $i\ne j$. Their geometric mean is at least one. We have
\[
 -\pi(Q(x)-m)\le z_x=-\pi\sum_i l_i\sigma_i(x)^2,\qquad
 |z_x|\le\pi\rho v_x\sqrt{\delta/\eps}.
\]
On each shell of fixed $m$, $\sum_{\{\pm x\}} z_x=0$ since the Galois group acts transitively on the embeddings and permutes the pairs. For $|z|\le B\sqrt u$, $0\le u\le1$, the exponential series gives $e^z-1-z\le u e^B$. Hence the increase in $\Th$ from all pairs other than $\{\pm1\}$ is at most $(\delta/\eps)E_d$, with
\[
 E_d=\sum_{\{\pm x\}\ne\{\pm1\},\ x\ne0}
              \exp\big(-\pi(m-d)+\pi\rho v_x\big).
\]
We show $E_d<0.075$.

\subh{Exceptional small traces.}
Apply Smyth's theorem \cite[\S1, p.~2]{smyth} to the totally positive algebraic integer $x^2$. Its average trace in its field of definition is $m/d$. Apart from $1$, the only exceptions to $m/d>1.77$ come from the following list. Here $V$ bounds $v_x^2/d$, obtained from the first two power sums. Each root determines at most one pair.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Minimal polynomial & Pairs at most & $t=m/d$ & $V$\\
\midrule
$X^2-3X+1$&2&$3/2$&$5/4$\\
$X^3-5X^2+6X-1$&3&$5/3$&$14/9$\\
$X^4-7X^3+13X^2-7X+1$&4&$7/4$&$43/16$\\
$X^4-7X^3+14X^2-8X+1$&4&$7/4$&$43/16$\\
\bottomrule
\end{tabular}
\end{center}
Bound each such pair by $\exp(-\pi((t-1)d-\rho\sqrt{dV}))$.

\subh{Remaining pairs.}
For $m=dt$ an upper bound per pair is
\[
 f_d(t)=\exp\left(-\pi\left((t-1)d-\rho(d-\tfrac12)\sqrt{t^2-1}\right)\right)
\]
by $\sqrt{d(d-1)}\le d-1/2$. This decreases for $t\ge1.77$. Below $2d$ the nonexceptional pairs contribute at most $2^df_d(1.77)$ by the modulo two argument. For $d=4$ they contribute zero since $m$ is integral and $7.08<m<8$ is impossible.

Below $9d/4$ the nonzero vectors inject into $\OO_F/3\OO_F$ by the triangle inequality. Thus the band $2d\le m<9d/4$ contributes at most $3^df_d(2)/2$. Above this band put $g(m)=f_d(m/d)$. For $m\ge9d/4$,
\[
 -(\log g)'\ge\pi(1-9\rho/8)>2+1/6,\quad
 -(\log g)'\le\pi,\qquad (\log V_d)'\le1/6 .
\]
Consequently the last part is at most
\[
 \int_{9d/4}^\infty -g'(m)V_d(m)\ud m
 \le(\pi/2)g(9d/4)V_d(9d/4)\le 4^df_d(9/4).
\]
Adding the estimates gives the following outward bounds.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
$d$&Exceptional&Other $m<2d$&Band&Tail&Sum bound\\
\midrule
4 &0.03701&0&0.01887&0.01149&0.068\\
$\ge5$&0.00784&0.03604&0.00991&0.00461&0.059\\
\bottomrule
\end{tabular}
\end{center}
The exceptional estimates decrease for $d\ge4$. For the remaining three bounds the ratios as $d$ increases are $b\exp(-\pi(t-1-\rho\sqrt{t^2-1}))<1$ with $(b,t)=(2,1.77),(3,2),(4,9/4)$ respectively. Finally the main pair loses
$1-e^{-\pi\delta}\ge(\delta/\eps)(1-e^{-\pi\eps})>0.089\,\delta/\eps$
when $\delta>0$. Subtracting the upper bound for the increase proves \eqref{near}, including equality at zero. This proves the totally real case of Theorem~\ref{pos}.

\section{CM fields with transitive infinite places}\label{cm}
Let $K$ be a CM field of degree $d\ge4$ with transitive automorphism action on its infinite places. We write $\bar u$ for the image under the involution described in Section~\ref{trans}.

\subsection{Counting equal tuples}
Put $d=[K:\QQ]$ and $\omega=|\mu(K)|$. Count all $d$ embeddings, so each archimedean place occurs twice. With $s_i$ equal on conjugate embeddings and $\prod s_i=1/\NN(I)$ put
\[
 x_i(u)=s_i^2|\sigma_i u|^2,\quad Q(u)=\sum_i x_i(u),\quad
 \Th_{\rm CM}=\frac1{\omega}\sum_{0\ne u\in I}e^{-\pi(Q(u)-d)}.
\]
This is the usual Euclidean lattice in real dimension $d$, using $\sqrt2 s_i$ times the real and imaginary parts at each place. The trivial class has $\Th_{\rm CM}>1$. For $J=(u)I^{-1}$ put $m=\NN(J)$. Then $Q(u)\ge d\,m^{2/d}\ge d+2\log m$.

The tuple $(x_i(u))_i$ determines $u\bar u$ and thus $J\bar J$. For each pair of distinct conjugate prime ideals of which the exponents in $J$ sum to $e$, there are at most $e+1\le 2^e$ choices, bounded by the contribution of the pair to $m$. For a fixed prime of conjugation the exponent is determined. Hence there are at most $m$ possible ideals $J$. For a fixed $J$, the ratio of any two elements in the tuple is a unit with all absolute values one, hence a root of unity. A tuple therefore contributes at most
\[
 m e^{-\pi(Q-d)}\le e^{-(\pi-1/2)(Q-d)}.
\]
For two distinct tuples the nonzero difference $u\bar u-v\bar v$ belongs to $I\bar I$. Consequently $\prod_i|x_i(u)-x_i(v)|\ge1$. The proof of Lemma~\ref{lag} applies without change to the list of \emph{distinct tuples} ordered by $Q$.

\subsection{Away from the origin}
Fix the parameters
\[
 \begin{array}{c|ccc}
 d&4&6&\ge8\\ \hline
 \eta_d&0.08&0.02&0.008\\
 h_d&0.21&0.155&0.10
 \end{array}
\]
and let $\delta=\min_{u\ne0}Q(u)-d$. If $\delta\ge\eta_d$, repeat the prefix argument with $B_1=\eta_d$ and $B_n=ds_n$ for $2\le n\le15$. The first fifteen distinct tuples contribute at most $\sum_{i=1}^{15}\exp(-(\pi-1/2)b_i)$. After those tuples we count actual pairs $\{\pm u\}$, with weight $2/\omega\le1$. If there is a sixteenth tuple below $2d$, at least fifteen pairs have already been used. The modulo two and volume bounds of Section~\ref{realfar} apply in this Euclidean lattice. The resulting upper bounds are as follows.
\begin{center}
\begin{tabular}{crrr}
\toprule
$d$ & First tuples & Middle & Outer\\
\midrule
4&0.975&0&0.00042\\
6&0.981&0.0061&0.000013\\
$\ge8$&0.987&0.0011&0.000001\\
\bottomrule
\end{tabular}
\end{center}
Here the middle term for $d\ge6$ is at most $2^d e^{-0.492\pi d}$. All bounds in the final row decrease starting at eight. Thus $\Th_{\rm CM}<1$.

\subsection{Near the origin}
If $0<\delta<\eta_d$, the minimizing element has $m=1$, and we can normalize it to $1$ with $I=\OO_K$. Put $s_i^2=1+z_i$. Then $\sum(z_i-\log(1+z_i))=\sum z_i=\delta$ and
\[
   \sum z_i^2\le c_d\delta,\qquad c_4=2.04,\quad c_d=2.36\quad(d\ge6).
\]
In degree four the two distinct places have reciprocal weights, giving $2\delta+\delta^2/2$ on the left. In higher degrees $z_i<0.266$ since $0.266-\log(1.266)>0.03$. The ratio $(z-\log(1+z))/z^2=\int_0^1 t/(1+tz)\,\ud t$ is decreasing and exceeds $1/2.36$ at $0.266$.

For $v\in\OO_K$ nonzero and not a root of unity put $a_i=|\sigma_i v|^2$ and $L=\Tr_{K/\QQ}(v\bar v)=\sum a_i$. This is an even integer. By the small-trace theorem recalled in Section~\ref{realnear}, $L\ge1.5d$, with equality only for roots $v\bar v$ of $X^2-3X+1$. As the $a_i$ occur in equal pairs, $\sum a_i^2\le L^2/2$. On every automorphism orbit the random variable $Q(v)-(1+\delta/d)L$ has mean zero by transitivity. Its absolute value is at most
\[
  \left|\sum_i z_i(a_i-L/d)\right|
       \le L\sqrt{c_d\delta(1/2-1/d)}
       \le h_d L\sqrt{\delta/\eta_d}.
\]
A convex function on a symmetric interval lies below the chord joining its endpoint values. The increase of the exponential weight averaged over that orbit is therefore at most
\[
 e^{-\pi(L-d)}\left(\cosh(\pi h_d L\sqrt{\delta/\eta_d})-1\right)
 \le\delta E_d(L),\qquad
 E_d(L)=\frac{\exp(-\pi((1-h_d)L-d))}{2\eta_d}.
\]
The last step uses the power series for $\cosh$ and $\cosh(x)-1\le e^x/2$ for $x\ge0$.

Below $2d$ the weighted count (one per $\omega$ elements) is at most $2^d$. In degree four only $L=6$ can occur there after excluding roots of unity. Its at most two tuples have $m=1$, so the count is at most two. In degree six use $L\ge10$ by evenness. The bands from $2d$ to $9d/4$ and from $9d/4$ to $4d$, each open on the right, have weighted counts at most $3^d/2$ and $4^d/2$ by reduction modulo three and four. Beyond $4d$, $(\log V_d)'\le1/8$. The integral bound with rate $\pi(1-h_d)$ gives at most $0.55\cdot5^d E_d(4d)$ after dividing by $\delta$. Thus the increases divided by $\delta$ are bounded by
\begin{center}
\begin{tabular}{crrrr}
\toprule
$d$& $L<2d$ & $[2d,9d/4)$ & $[9d/4,4d)$ & $L\ge4d$\\
\midrule
4&1.224&0.174&0.046&0.00001\\
6&0.728&0.021&0.0022&0.00001\\
$\ge8$&2.425&0.00039&0.000015&0.00001\\
\bottomrule
\end{tabular}
\end{center}
Every bound on the last row decreases starting at eight. For example the first has ratio $2e^{-0.35\pi}<1$. Each row sums to less than $2.5$, while the roots of unity lose $1-e^{-\pi\delta}>2.5\delta$. If $\delta=0$ the class is trivial by the same norm argument as before. This completes the proof of Theorem~\ref{pos}.

\subh{Curvature at the maximum.}
In both cases of Theorem~\ref{pos} with $d\ge4$, set $s_i^2=e^{tb_i}$ with $\sum b_i=0$, repeating each complex place twice. Let $R$ denote $\Th$ or $\Th_{\rm CM}$, respectively. At zero only roots of unity have squared length $d$ by Kronecker's theorem. Discreteness and $Q_t\ge e^{-|t|\|b\|_\infty}Q_0$ preserve the gap to the other vectors for small $t$. Hence
\[
 \delta(t)=\tfrac12 t^2\|b\|_2^2+O(t^3),\qquad
 R''(0)\le
 \begin{cases}
 -(7/15)\|b\|_2^2 & \text{in the totally real case},\\
 -(\pi-2.5)\|b\|_2^2 & \text{in the CM case}.
 \end{cases}
\]
Indeed use \eqref{near} in the first case and retain the exact root-of-unity loss $1-e^{-\pi\delta}$ in the second. Gaussian decay justifies differentiation. Thus the Hessian of $h^0$ is also negative definite in these coordinates.

\section{A quantitative test in real cyclotomic fields}\label{cyc}
Let $p\ge11$ be prime and $F=\QQ(\zeta_p)^+$ of degree $d=(p-1)/2$.
For a unit $W$ and $t\in\ZZ$ prime to $p$, set
\[
 \Th_t(W)=\Th\big(\OO_F,(|\sigma_i W|^{t/p})_i\big).
\]
Replacing $W$ by $Wg^p$ for a unit $g$ transports $x$ to $g^{-t}x$, preserving each summand.

\begin{corollary}\label{gap}
If $W$ is a $p$th power in $F$, then $\Th_t(W)=\Th(D_0)>1$.
Otherwise for every $t$ prime to $p$,
\[
                      \Th_t(W)<1-\frac{d}{10p^2}.
\]
\end{corollary}

\begin{proof}
If $W=g^p$ with $g\in F$, then $g$ is a unit by valuations. This proves the first assertion. In the second case \eqref{far} suffices if $\delta\ge\eps$, since $d/(10p^2)\le5/1210$. Otherwise let $x_0$ minimize $Q$ as before. It is a unit, and $\eta=W^t x_0^p$ is a unit distinct from $\pm1$ since $p$ is odd and $p\nmid t$. Put $y_i=\log|\sigma_i\eta|$, so $l_i=2y_i/p$. The nonzero integer norm of $\eta^2-1$ gives
\[
 \prod_i 2\sinh|y_i|=|\NN(\eta^2-1)|\ge1.
\]
The concavity of $\log(2\sinh y)$ on $y>0$ implies
$d^{-1}\sum_i |y_i|\ge\log((1+\sqrt5)/2)>0.48$. Hence
\[
 \delta\ge (1/2-\rho/6)\|l\|_2^2>0.4d/p^2.
\]
At the origin the same trace and packing estimates, now without the factor $\exp(\pi\rho v_x)$, give
\begin{align*}
 \Th(D_0)-1
 &\le 2e^{-\pi d/2}+3e^{-2\pi d/3}+8e^{-3\pi d/4}
       +2^d e^{-0.77\pi d}
       +\frac{\pi V_d(2d)}{\pi-1/4}e^{-\pi d}\\
 &<0.04d/(2d+1)^2 .
\end{align*}
For the last inequality check $d=5$ and note that each summand decreases by a factor at most $1/4$ per step, whereas $d/(2d+1)^2$ decreases by a factor greater than $1/2$. Now apply \eqref{near}, since $0.014\cdot0.4/0.03-0.04>0.1$.
\end{proof}

\subh{Relation to Vandiver's conjecture.}
Let $G=\Gal(F/\QQ)$, let $\omega$ denote the Teichm\"uller character on $(\ZZ/p\ZZ)^\times$, and fix an even weight $2\le j\le p-3$. Write $\sigma_s$ for the automorphism induced by $\zeta_p\mapsto\zeta_p^s$. Set
\[
 y_s=2-\zeta_p^s-\zeta_p^{-s},\qquad
 W=\prod_{s=1}^d y_s^{e_s},\qquad
 e_s\equiv s^{-j}\pmod p,\quad \sum_s e_s=0 .
\]
The sum of the residues vanishes by character orthogonality, so the lifts exist. At prime conductor the circular numbers of \cite[pp.~2176--2177, proof of Lemma~5.1]{gk} are generated by signs and the $y_s$. Indeed the norm to $F$ gives $y_1$, and the norms to nontrivial subfields give products of its conjugates. All $y_s$ generate the same prime ideal over $p$. Intersecting with units therefore gives signs and the ratios $y_s/y_1$, and $W$ is a unit.

In additive notation put $U=\OO_F^\times\otimes\ZZ_p$, let $C$ be the span of these ratios, and put $e=d^{-1}\sum_s\omega^{-j}(s)\sigma_s$. By Dirichlet's unit theorem the representation on units over characteristic zero is the regular representation minus its trivial summand, so $eU$ is free of rank one. Choose $c\in(\ZZ/p\ZZ)^\times$ with $c^j\not\equiv1\pmod p$ and set $T=e[y_c/y_1]/(\omega^j(c)-1)$. Applying $\sigma_s-1$ to $[y_c/y_1]$ gives the same result as applying $\sigma_c-1$ to $[y_s/y_1]$. Hence $e[y_s/y_1]=(\omega^j(s)-1)T$ and $eC=\ZZ_p T$. In $U/pU$,
\[
 (\sigma_c-1)[W]=\sum_s s^{-j}\sigma_s[y_c/y_1]=d\,e[y_c/y_1].
\]
Also $\sigma_s[W]=s^j[W]$ modulo $p$ by reindexing the product, since the coefficient differences are multiples of $p$ with sum zero. Therefore $[W]=dT$ modulo $pU$.

The semisimple Gras index formula \cite[p.~2197, (8.1) and footnote~4]{gk}, with a sufficiently large truncation exponent, gives $|e\,\mathrm{Cl}(F)[p^\infty]|=[eU:eC]$. Since $eU$ has rank one, this index exceeds one precisely when $T\in p\,eU$, equivalently $[W]=0$ in $U/pU$. Thus the component is nonzero exactly when $W$ is a $p$th power. Corollary~\ref{gap} separates the two outcomes by a single Gaussian sum. Bounding that sum for these particular units independently of their power status remains open here.

\section{Verification and reproducibility}\label{certs}

\subh{Rational certificates.}
The arithmetic in the tables involves only small finite ranges and elementary functions. To check upper bounds for $e^{-x}$ for $x\ge0$, one may use the reciprocal of a positive Taylor partial sum for $e^x$. To enclose a logarithm of $x>0$ one may expand $2\operatorname{arctanh}((x-1)/(x+1))$ with a geometric tail bound. Square roots can be bounded by integer squaring. The companion repository \texttt{arakelov-size-s3-counterexample} includes the following Python scripts using only the standard library. Run them from its root.
\begin{verbatim}
    python -B -O checks/verify.py
    python -B -O checks/direct.py
    python -B -O checks/verify_h0.py
    python -B -O checks/cm_high_check.py
\end{verbatim}
The first checks the short-vector table, tail bounds and Fourier constants. The second verifies the pair counts and the full interval in Section~\ref{integral} by direct lattice enumeration. The other two check the numerical inequalities for the totally real and CM fields, including the integer comparisons in Section~\ref{realfar}. All checks remain active with Python optimization enabled. The optional \texttt{crosscheck.gp} uses floating-point PARI/GP calculations at two precisions and is independent of the proofs.

\subh{An additional check on local behavior.}
For clarity, the local second derivative test in \texttt{verify.py} is redundant for Theorem~\ref{thm}. Use coordinates $\log s_i^2$ on the sum-zero plane. At each $C_\ell$ the gradient vanishes and the restricted Hessian of $S$ is scalar, since the point is fixed modulo the lattice by every coordinate permutation. The scalar is half the restricted trace. For $y_i=s_i^2|\sigma_i v|^2$ and $Q=2\sum y_i$, a single pair contributes
\[
 e^{-\pi(Q-6)}\left(\frac{2\pi^2}{3}\sum_{i<j}(y_i-y_j)^2-\frac{\pi Q}{3}\right).
\]
This follows by taking half the trace against the orthogonal projection $\mathrm{Id}-\mathbf1\mathbf1^{\mathsf T}/3$. Differentiation is justified on compact sets by Gaussian decay. The absolute contribution is at most $\pi^2Q^2e^{-\pi(Q-6)}/3$. For $Q\ge12$ the sum of these bounds is at most
\[
 \frac{\pi^2}{3}\frac{\pi}{\pi-5/12}\,12^2 V(12)e^{-6\pi}<0.006
\]
by the argument of~\eqref{pack6}, using $(\log(b^2 V(b)))'\le5/12$ and $-(b^2e^{-\pi(b-6)})'\le\pi b^2e^{-\pi(b-6)}$ there. The resulting scalar intervals at $0,D,-D$ are respectively
$[-0.705,-0.693]$, $[-0.711,-0.699]$ and $[1.397,1.410]$.

\newpage
\subh{What the comparisons require.}
To test the conjecture it suffices to bound the one-sided tail at $0$ and take the twelve indicated pairs at $D$. In this comparison every extra summand at $D$ is favorable. To locate the global extrema we use all three values. A uniform absolute error of $0.037$ alone would be much larger than the gap between $D$ and $0$. The vanishing factor in \eqref{error} lets the gap to $-D$ control this error everywhere on the torus.

\subh{Scope and preparation.}
The positive results incorporate and revise the working note \cite{prior}. The counterexample refutes the proposed universal inequality. It leaves open the behavior of other totally imaginary non-CM fields. AI tools were used extensively for the mathematical investigation, writing, code and internal checks. The arguments have not been formally verified or externally peer reviewed.

\end{document}